\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,booktabs}
\usepackage[a4paper,margin=26mm]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\pack}{\rho^{\{2\}}}
\newcommand{\ff}{\gamma_f}
\title{Extremal packing profiles for Vizing's domination bound}
\author{\href{https://orcid.org/0009-0006-1237-7763}{Chengyi Fang}}
\date{9 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Aliabadi and Krop's factor-parameter bounds for the domination number of a
Cartesian product attain their normalized minimum on a diagonal line of the
parameter box. We realize every rational point on that line by connected split
graphs. The same profiles can be realized with fractional domination at the
lower bound given by an integer two-packing. For every such rational profile,
the domination ratio of the Cartesian square can grow without bound while
all four unnormalized factor invariants stay fixed. The constructions use
intersecting block systems, split incidence graphs and repeated block
vertices.
\end{abstract}

\section{The parameter line}

All graphs are finite, simple and nonempty. We use \(\gamma(G)\) for the
domination number of a graph \(G\) and \(\rho(G)\) for the maximum
number of pairwise disjoint closed neighbourhoods. A two-packing
function is a nonnegative integer function \(u\) on \(V(G)\) such that
\(\sum_{z\in N[v]}u(z)\le2\) for each \(v\). Its maximum possible total
weight is \(\pack(G)\). A fractional dominating function is a nonnegative
real function \(f\) on \(V(G)\) with \(\sum_{z\in N[v]}f(z)\ge1\) for
every \(v\). Its minimum total weight is \(\ff(G)\).
For any feasible pair \(u,f\), summing \(u(v)/2\) times the constraints
on \(f\) gives
\[
 \tfrac12\sum_v u(v)
 \ \le\ \sum_z f(z)\sum_{v\in N[z]}\tfrac12 u(v)
 \ \le\ \sum_z f(z).
\]
Thus \(\ff(G)\ge\pack(G)/2\).

Aliabadi and Krop prove
\(\gamma(G\square H)\ge(2/3)\gamma(G)\gamma(H)\) and study limits
of factor-parameter inequalities \cite[Section 6]{ak}.
For the two pairs
\[
 \left(\frac{\rho(G)}{\gamma(G)},\frac{\pack(G)}{2\gamma(G)}\right),
 \qquad
 \left(\frac{\rho(H)}{\gamma(H)},\frac{\pack(H)}{2\gamma(H)}\right),
\]
their Proposition~6.1 gives the normalized value \(2/3\) whenever both
pairs are \((p,1/2)\) with \(0<p\le1/3\). Their Remark~6.3 leaves
realizability by graph parameters open. We give witnesses on the
entire rational part of this line.

\begin{theorem}\label{thm:fractional}
Let \(m,r,L\) be positive integers with \(r\le m\).
There is a connected split graph \(G_{m,r,L}\) such that
\[
 \bigl(\gamma(G_{m,r,L}),\rho(G_{m,r,L}),
       \pack(G_{m,r,L}),\ff(G_{m,r,L})\bigr)
   =\left(3m,r,3m,\frac{3m}{2}\right)
\]
and
\[
 \frac{\gamma(G_{m,r,L}\square G_{m,r,L})}
      {\gamma(G_{m,r,L})^2}\ge 5L .
\]
In particular, if \(p=a/b\) with \(a,b\) positive integers and
\(p\le1/3\), take \(m=b\) and \(r=3a\). The profile
\((p,1/2)\) is realized with
\(\ff(G_{m,r,L})/\gamma(G_{m,r,L})=1/2\), and the four integers or
rational numbers defining the factor profile are independent of \(L\).
\end{theorem}

A graph is split when its vertices can be divided into a clique and
an independent set. Split graphs are chordal, so Aharoni and Szab\'o's
theorem gives Vizing's conjectured inequality for each of our factors
against any partner \cite{as}. The conclusion concerns the information
supplied by the factor statistics. The actual product ratio can be
arbitrarily large on the line where the factor-only bound is \(2/3\).
The estimates of \cite[Theorems 1.1 and 1.4]{ak} include the domination
number of a residual set after a packing is chosen, an additional
quantity outside this profile. Split incidence graphs already give
unbounded \(\gamma/\rho\) \cite[Section 8.2]{bcgy}. Here the coordination
with integer and fractional packing values places the construction
on the specified line.

\section{Realization with minimum fractional domination}

For a finite family of nonempty blocks on a point set, give each
block a distinct vertex and declare two vertices adjacent when they
are both points or when a point belongs to the block of the other
vertex. Each block vertex \(B\) has \(N[B]\subseteq N[x]\) for every
point \(x\) on it. Consequently replacing selected block vertices by
incident points can only enlarge the dominated set. A subset of the
points dominates if and only if it meets every block. The family is
nonempty, so any such subset also dominates the point clique. Thus the
domination number equals the transversal number of the blocks.
In the other direction, a point carrying packing weight can move that
weight to an incident block vertex, because the membership of each
closed neighbourhood in the corresponding constraints is symmetric.
We use this observation in graphs where all points lie on some block.

\begin{proof}[Proof of Theorem~\ref{thm:fractional}]
Start with \(m\) disjoint systems of six old points. For every four-set
in each system make two labeled block vertices with that four-set as
their old neighbours. Partition the \(m\) systems into \(r\) nonempty
groups. For each pair of block vertices from distinct systems in one
group, add a separate point incident with the two vertices of the pair.
Finally replace every block vertex by \(L\) independent vertices with
the same point neighbours. All points form one clique, so the graph
is connected.

Within a system every pair of four-sets meets. Within a group but
across systems each pair of original block vertices meets in its
added point, so the same holds for its copies. Across groups the
point neighbours are disjoint. The closed neighbourhoods of
distinct block vertices meet exactly when they have a common point
neighbour. By moving any packing weight from points to blocks as above,
we may calculate \(\rho\) on the blocks, where its value is \(r\).

Choosing three old points in each system meets every block.
Conversely let a point transversal contain \(h\) old and \(j\) added
points, and let \(u\) be the number of four-sets in the systems which
miss the selected old points. Their \(2Lu\) block copies must all be
hit by the added points, each of which is incident with \(2L\)
block copies. Hence \(j\ge u\). Keep the \(h\) old points and add one
old point from each of those uncovered four-sets. The result hits
every four-set using at most \(h+u\le h+j\) points. Hitting every
four-set on six points requires at least three points. It follows
that \(\gamma=3m\).

To compute \(\pack\), move all weight from points to blocks. In any
one system, summing the six old point constraints counts each unit
of weight four times and gives at most \(12\). The total integer
packing weight is at most \(3m\). Partition the six points of each
system into three pairs and put one unit on one block copy
complementary to each pair. Every old point receives weight two.
Each added point receives weight at most two because it sees
copies of two original block vertices and each original vertex
receives at most one unit. Every block vertex also meets its own
capacity. This realizes \(3m\). Assigning fractional domination
weight \(1/4\) to each old point gives total \(3m/2\). This hits
every block at weight one, and every point sees the entire clique.
The packing bound on fractional domination gives equality.

There are \(30mL\) block vertices, denoted by the set \(I\). Each old
point is adjacent to precisely \(20L\) of them, since it belongs to
\(\binom{5}{3}\) four-sets. Each added point is adjacent to \(2L\) block
vertices. In the Cartesian square a vertex with two point coordinates
covers no element of \(I\times I\). A vertex with two block coordinates
covers only itself there. A vertex with one point coordinate covers at
most \(20L\) elements there, because its block coordinate is fixed
throughout that intersection. Therefore
\[
 \gamma(G_{m,r,L}\square G_{m,r,L})
 \ \ge\ \frac{(30mL)^2}{20L}=45m^2L,
\]
as asserted.
\end{proof}

\section{Projective-plane and triple-system examples}

There is a second realization based on two familiar intersecting
block systems. The all-triples seed is the graph \(S_3\) of
Bonamy, Csik\'os, Gujgiczer and Yuditsky \cite[Section 8.2]{bcgy},
who calculated its domination and packing numbers. We use its
integer two-packing value and combine it with odd-order planes.

\begin{lemma}\label{lem:seeds}
The split incidence graph of all triples on five points has
\((\gamma,\rho,\pack)=(3,1,3)\).
For an odd prime power \(q\), the split incidence graph of the lines
of \(\mathrm{PG}(2,q)\) has \((\gamma,\rho,\pack)=(q+1,1,q+1)\).
\end{lemma}
\begin{proof}
Both block families are pairwise intersecting. Each graph has
diameter two, so \(\rho=1\). For the triples, the transversal
number is three. Moving packing weight to blocks and summing the
five point constraints bounds its weight by \(\lfloor 10/3\rfloor=3\).
The triples \(012,034,123\) attain it.

A projective line hits all lines. Any \(q\) points meet at most
\(q(q+1)<q^2+q+1\) lines, so the transversal number is \(q+1\).
A two-packing of distinct lines is an arc in the dual plane.
A doubled line excludes every other line, so it remains to compute
the largest arc. If an arc has \(q+2\) points, each line through an
arc point contains a second arc point, as the other \(q+1\) arc
points use the \(q+1\) lines through the chosen point. No arc can
have more than \(q+2\) points by the same pencil count. For an arc
of size \(q+2\), the lines through an outside point would partition
the arc into pairs, impossible since \(q\) is odd. In homogeneous
coordinates the points \((1,t,t^2)\), \(t\in\mathbb F_q\), together
with \((0,0,1)\), form an arc of size \(q+1\). The determinant for
three finite parameters is a nonzero Vandermonde determinant.
With \((0,0,1)\) and two finite parameters the determinant is the
nonzero difference of those parameters. Duality gives an integer
two-packing of \(q+1\) lines.
\end{proof}

\begin{theorem}\label{thm:gluing}
Each rational \(0<p\le1/3\) has a connected split incidence
realization of \(\rho/\gamma=p\) and \(\pack/\gamma=1\) formed by
combining triple systems and odd projective planes. At \(p=1/4\)
one may take the diameter-two incidence split graph with
13 points and 13 lines from \(\mathrm{PG}(2,3)\). For any two graphs
\(G,H\) assembled from these systems,
\[
  \gamma(G\square H)\ge\frac{65}{36}\gamma(G)\gamma(H).
\]
For a single plane of order \(q\), writing \(v=q^2+q+1\),
\[
  \frac{v^2}{q+1}\le\gamma(G\square G)\le v(q+3).
\]
\end{theorem}
\begin{proof}
Use disjoint systems with a single clique on all their points.
The transversal number sums over systems. Block packings also
decouple across systems, so \(\rho\) is their number and
\(\pack\) is the sum of their transversal numbers \(g_i\).
For \(p=a/b\) choose an odd prime power \(q\) with \(d=q+1>3\) and
\(d\ge b/a\). Take \(da-b\) triple systems and \(b-3a\) plane
systems. These counts are nonnegative and sum to \((d-3)a>0\).
The total transversal number is \((d-3)b\).

For a block system \(i\) let \(v_i\) be its number of blocks and
\(\Delta_i\) the largest number of blocks through a point.
The parameters \((v_i,\Delta_i,g_i)\) are \((10,6,3)\) for the
triples and \((q^2+q+1,q+1,q+1)\) for a plane. A product vertex
can cover block pairs from at most one ordered pair of systems
\((i,j)\), and at most \(\max(\Delta_i,\Delta_j)\) such pairs.
There are \(v_i v_j\) pairs in this rectangle. Since
\(v_i/g_i\ge13/4\) and \(v_i/(\Delta_i g_i)\ge5/9\), applying
the latter bound to the system with the larger \(\Delta\)
gives
\[
 \gamma(G\square H)\ge
       \sum_{i,j} \frac{v_i v_j}{\max(\Delta_i,\Delta_j)}
   \ge \frac{65}{36}\sum_{i,j}g_i g_j .
\]
This counting argument gives \(v^2/(q+1)\) for one plane squared.
For the upper bound write \(X\) for the point clique, \(I\) for
the blocks, choose a line transversal \(T\subset X\) of size
\(q+1\) and a point \(x\). The union of \(T\times I\),
\(I\times\{x\}\), and \(\{x\}\times X\) dominates the square.
The set \(T\times I\) dominates both \(I\times I\) and
\(X\times I\) by the definition of \(T\) and the clique edges.
The second and third sets dominate \(I\times X\) and
\(X\times X\), respectively. Their total size is \(v(q+3)\).
\end{proof}

\paragraph{Related work and attribution.}
Han's label certificates and fractional clique-partition bound
address other mechanisms for Cartesian domination \cite{han}.
The present results realize a specific factor profile and bound
the actual domination of explicit squares. The constructions
originate in the
\href{https://github.com/F1Justin/MathLab/blob/9b0477471e203ca7fcc041c45db1032e6a021ef9/research/phase-three/vizing.md}{29 November 2026 MathLab note}.
A standard-library Python program checks the small seed graphs and
representative fractional-construction witnesses. The proofs above
handle the general parameters. Chengyi Fang initiated, funded and
directed the project and is the contact for corrections. AI systems
developed and checked the arguments in separate contexts and prepared
the manuscript. The project sponsor has not independently checked
the proofs.

\end{document}